\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,upquote}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\hypersetup{pdftitle={The minimum period for nine nonattacking queens},pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\lin}{lin}

\newcommand{\Ph}{\Phi}
\newcommand{\repo}{\href{https://github.com/long-mathematics/queen-polynomials}{\texttt{long-mathematics/queen-polynomials}}}
\title{The minimum period for nine nonattacking queens}
\author{Christopher D. Long}
\date{January 4, 2027}
\begin{document}
\maketitle
\begin{abstract}
The number of ways to place nine mutually nonattacking queens on an
$n\times n$ board has minimum quasipolynomial period
$5\,342\,931\,457\,063\,200$ and least eventual linear recurrence order
$1269$. We determine its reduced denominator by computing the contributions
of faces at roots of unity. In particular, the denominator-$37$ vertex
found by Parker belongs to one of eight classes contributing to a
genuine double pole. This disproves Kot\v{e}\v{s}ovec's proposed period
and denominator. The computer-assisted proof uses Parker's eight-queen
theorem, an enumeration of $33\,606$ shapes, and a formula for the leading
pole in terms of quotient cones. The same method gives the sharp maximum
vertex denominator $57$ for ten queens and proves double poles at primitive
roots of unity of orders $56$ and $57$.
\end{abstract}

\section{Results and background}
Let $a_q(n)$ count unordered placements of $q$ nonattacking queens,
$A_q(z)=\sum_{n\ge0}a_q(n)z^n$, and $D_q$ its reduced denominator with
constant term one. Write $e_q(m)$ for the multiplicity of $\Ph_m$ in $D_q$.
Chaiken, Hanusa and Zaslavsky \cite{CHZ1,CHZ2,CHZ4} developed the
inside-out polytope theory of this problem. With $F_1=F_2=1$ the Fibonacci
numbers, put $b(m)=\min\{j:F_j\ge m\}$ for $m>1$. The prediction of
Kot\v{e}\v{s}ovec \cite{K,OEIS}, as formulated in \cite{P8}, is
$e_q(m)=\max(0,2(q-b(m)+1))$ for $m>1$. In particular it predicts
period $\lcm(1,\ldots,F_q)$ and recurrence order $1197$ at nine.

Parker \cite{P8} proved the predicted denominator at eight.
Parker and Arellano \cite{PA} study the top ten coefficients and
obtain multiplicities through order eight. Parker \cite{PV} also
disproved the Fibonacci vertex bound of \cite{CHZ4} with examples of
denominators $37,56,109$ for nine, ten and eleven queens. He explicitly
left open the possibility that $37$ disappears from the period.
Cancellation can occur because a vertex may contribute to several signed
counts, and even within a slice a permitted frequency may be absent.

\begin{theorem}\label{main}
For nine queens,
\[
 D_9(z)=D_8(z)\left((1-z)\prod_{m=2}^{34}\Ph_m(z)\right)^2\Ph_{37}(z)^2.
\]
The minimum period is $37\lcm(1,\ldots,34)=5\,342\,931\,457\,063\,200$.
The least order of an eventual homogeneous linear recurrence with
constant coefficients is $1269$.
\end{theorem}

\begin{theorem}\label{transfer}
For every $q\ge1$, $e_q(1)=2q+1$. For the indicated orders,
$e_q(m)=\max(0,2(q-j+1))$ with $j$ as in the table.
\[
\begin{array}{c|cccccccc}
m&2&3&4,5&6\text{--}8&9\text{--}13&14\text{--}21&
22\text{--}34,\ 37&56,\ 57\\ \hline
j&3&4&5&6&7&8&9&10
\end{array}
\]
The maximum denominator of a vertex of the ten-queen inside-out polytope
is $57$. Here a vertex is a vertex of the unit board product intersected
with a selection of attack hyperplanes.
\end{theorem}

Thus the multiplicity prediction fails at $37$ for every $q\ge9$ and
at $56,57$ for every $q\ge10$. We do not determine the entire
ten-queen denominator. Both $56$ and $57$ divide the nine-queen period,
so their new poles do not by themselves enlarge that period. Our proofs use finite enumerations described
below. All code and exact certificates are in \cite{code}.

\section{Localization at a finite character}
We give a lattice argument in arbitrary dimension. Related local
formulas include those of Berline and Vergne \cite{BV} and
Peterson \cite{Pet}. The version needed here keeps the full lattice
in the span of each face, including for composite root orders.

Let $C$ be a pointed rational polyhedral cone spanning a real space
with lattice $M$, and let $h:M\to\Z$ be strictly positive on
$C\setminus\{0\}$ after linear extension. For a primitive $d$th root
$\zeta$, write $\chi(v)=\zeta^{h(v)}$. Call a face $F$ singular if
$\chi$ is trivial on $M_F=M\cap\lin F$. Let $\pi_F$ be the quotient
by $\lin F$, with lattice $M/M_F$. For singular $F$ the character
descends to this lattice. Denote the value there of the multivariate
lattice generating function of $\pi_F C$ by $T_F$, when regular.
For a face let $L_F$ be the integral of $\exp(-h(x))$ on $F$ with
measure normalized by $M_F$, with $L_{\{0\}}=1$.

\begin{theorem}\label{loc}
Let $r$ be the maximum dimension of a singular face of $C$. Then
$T_F$ is regular at the indicated character for every singular
$r$-face. The series $G_C(z)=\sum_{v\in C\cap M}z^{h(v)}$ has pole
order at most $r$ at $\zeta$, and
\[
 \lim_{\epsilon\downarrow0}\epsilon^r G_C(\zeta e^{-\epsilon})
 =\sum_{\substack{F\ \mathrm{singular}\\\dim F=r}}L_F T_F .
\]
\end{theorem}
\begin{proof}
Use lattice indicators and let $X^v$ translate a support by $v$.
For a rational polyhedron $Q$ whose recession cone $K$ is a nonsingular
face choose $u\in M\cap\operatorname{relint}K$ with $\chi(u)\ne1$.
Add a sufficiently large $d$-multiple of an interior lattice vector
relative to $K$ to a witness in $M_K$. Since $Q+u\subset Q$,
$(1-X^u)1_Q$ is supported on the part of $Q$ violating at least one
translated inequality. Inclusion-exclusion writes this indicator as
a sum of signed polyhedral indicators. Indeed, clear denominators and
round strict bounds on lattice points. A violation can occur only for
an inequality changing strictly along $u$. The recession cone of
the corresponding strip is the face of $K$ where that inequality has
zero slope. Nonempty intersections likewise have proper recession faces.

Starting with $C$, iterate, multiplying by common translation factors
to clear all branches. This gives an identity on $M$
\begin{equation}\label{identity}
 B1_C=\sum_i B_i1_{Q_i},
\end{equation}
where $B,B_i$ are Laurent polynomials in translations,
$B(\chi)\ne0$, and all recession cones $K_i$ are singular faces.
All series in the height variable are rational, for instance by the
same induction continuing to bounded sets with arbitrary nonzero
relative interior translations.

A bounded polytope plus $K_i$ projects to a bounded set modulo
$\lin K_i$, so only finitely many lattice cosets are occupied.
In one such coset, the lattice points are sandwiched between two
translates of $K_i$ by lattice vectors in that coset. For the inner
translate take any occupied point. For the outer translate move this
point backwards sufficiently far along a relative interior lattice
vector, using the bounded summand. For $K_i=\{0\}$ the assertion
is immediate. On this coset $\chi$ is constant. After multiplication
by $\epsilon^{\dim K_i}$ both translates have the same radial limit,
the coset character times $L_{K_i}$, by lattice Riemann sums.
The tail bound follows by summing over unit height shells in the
scaled cone, using polynomial volume growth and exponential decay.
Thus only dimension $r$ survives in \eqref{identity} after scaling by
$\epsilon^r$. This also proves the pole bound by rationality.

Fix a singular $r$-face $F$. Take the pointwise limit of
\eqref{identity} at $v+ku$ as $k\to\infty$, now with
$u\in M\cap\operatorname{relint}F$. The left indicator becomes
the pullback of $1_{\pi_F C}$ because only inequalities vanishing on $F$
remain. In particular this includes \emph{every} quotient lattice
point in the projected cone, since adding enough copies of $u$
makes an integral representative feasible. A term on the right
can survive only if $u\in K_i$, hence $F\subseteq K_i$ and $F=K_i$.
Its limiting indicator is that of its occupied cosets, pulled back,
by the same sandwich. Translation commutes with the limit, with each
monomial acting by its projected exponent. For $r=0$ take $u=0$.

The projected cone is pointed since $F$ is a face. Take multivariate
generating functions in the quotient, first in a common convergence
domain. The right side is a Laurent polynomial. The factor multiplying
the quotient series on the left evaluates to $B(\chi)\ne0$. This proves
regularity and identifies the sum of the weighted coset characters
for $K_i=F$ with $B(\chi)T_F$. Summing and dividing proves the formula.
\end{proof}

In the cone over a board slice a nonzero face is the cone over a face
$G$ of the slice. Singularity means that $d$ divides the least positive
integer $I(G)$ for which the dilated affine span meets the lattice.
This is the positive generator of the group of heights on $M_F$.
A single face is required since an lcm over several faces could
supply a spurious composite order.

\section{Attack selections and degree loss}
Give a square $(x,y)$ weight $u_{x+y}v_{x-y}$ in the rook polynomial.
Discard nonsquarefree weights and then set the remaining variables to
one. Equivalently, on labelled points expand the product of
$1-[f(p_i)=f(p_j)]$ over pairs and $f=x,y,x+y,x-y$. A selection
$S$ of attack equations contributes with sign $(-1)^{|S|}$.
Its count on $[0,n-1]^{2q}$ is the Ehrhart function of the corresponding
unit-cube slice at $N=n-1$ for $n\ge1$. We use standard Ehrhart theory
as in \cite{BZ,CHZ1}. The continuation gives zero at $n=0$ for $q>0$
by reciprocity. The centre is strictly inside all board bounds, so the
relative interior has no lattice point.

Write $C_s$ for the signed sum over connected selections on $s$
labels. By factoring over connected components \cite{P8},
\[
 \sum_{q\ge0} a_q(n)t^q
 =\exp\left(\sum_{s\ge1}C_s(n)t^s/s!\right).
\]
A connected graph contains a spanning tree of $s-1$ independent
equations, by peeling leaves. Thus $\deg C_s\le s+1$ and $C_1=n^2$.

A term $n^j\lambda^n$ in the root-of-unity expansion at size $s$ has
\emph{defect} $2s-j$. Defects add and frequencies multiply.
Only singletons cost zero among connected blocks, so the leading term
of $a_q$ is $n^{2q}/q!$. A frequency of order $m$ of largest degree
$j$ gives a pole of order $j+1$ at its inverse, by differentiating
the geometric series. By Theorem~\ref{loc}, for a connected term of
defect $\delta$ and order $m>1$ some face of ambient codimension
$c\le\delta$ has index divisible by $m$. Indeed its cone dimension is
$2s-c+1$, and shifting $N$ by one does not raise degrees.

\section{Small systems of differences}
\subsection{From a face to two graphs}
The affine equations of the face consist of the selected attacks and
pins to 0 or 1. Unless opposite pins occur on some axis, placing every
point at the same suitable integral corner solves them. Let $p\in\{1,2\}$
be the number of pinned axes. Remove one anchor pin on each such axis
by translation and replace the others by differences from their anchor.
These anchors account for $p$ ranks. After fixing one point as origin,
solve a spanning tree of attacks by scalar displacements along primitive
axis or diagonal directions. The remaining system has rank
\begin{equation}\label{h}
 h=c-p-(s-1)\le\min(s-1,\delta-s).
\end{equation}
Choose a nonsingular $h$-minor and put the other displacements equal
to zero. This solves the consistent affine system and contracts the
zero tree edges. The $h$ retained tree rows and $h$ further rows form
a nonsingular system on $h+1$ points modulo translations. A solution
denominator clears the original index, since the anchors can be restored
integrally at that dilation. Contraction need not preserve feasibility
in the box.

In these $2h$ rows only axis differences can have nonzero integer
right sides. Take the more numerous family as pure coordinate differences,
preferring axes in a tie. For diagonal majority use
$U=(x+y)/2,V=(x-y)/2$. The pure rows are then homogeneous, and the
inverse change is integral. In either basis the pure rows form two
forests by independence. Contract them separately, keeping integral
offsets. The $t\le h$ mixed rows give a square matrix whose transpose is
\[
 M=\begin{pmatrix}A\\ B\Sigma\end{pmatrix},
\]
where $A,B$ are reduced incidence matrices of connected multigraphs
of ranks $r,t-r$ on the same edge labels, and $\Sigma$ is diagonal
with entries $\pm1$. Connectivity follows from full rank after deleting
one row per graph. A loop is a zero column in its block. By Laplace
expansion $|\det M|$ is bounded by the number of complementary
spanning-tree pairs, hence by $\binom tr$. The denominator of the inverse
is $|\det M|$ divided by the gcd of its cofactors.

There is a further restriction. Every point has a pair of component
labels, one in each forest. Projected edges $ab,uv$ must lift to
$(a,u),(b,v)$ or $(a,v),(b,u)$. The union of endpoint pairs therefore
has size at most $h+1$. Test both pairings independently of the signs.

\subsection{Index bounds and finite certificates}
\begin{lemma}\label{bound}
For $h=0,\ldots,9$ the index is bounded respectively by
\[
 1,1,2,3,5,8,13,21,37,57.
\]
For $h=8$ an index above 34 must be 37. For $h=9$ an index above
55 must be 56 or 57.
\end{lemma}
\begin{proof}
For $h\le3$ use the binomial bound, with empty determinant one.
For $h=4,5$ only $t=h$ and smaller rank two need improvement.
A three-vertex graph with nonloop multiplicities $a,b,c$ has
$ab+ac+bc\le t^2/3$ trees, giving five and eight.

For $h=6$ only two rank-three graphs on six edges can exceed 13.
A loop leaves at most ten trees. Two disjoint parallel pairs exclude
eight triples, and three parallel edges exclude ten. With just one
repeated pair the underlying simple graph is $K_4$ minus an edge.
It has eight trees, of which at most five use the repeated edge,
since deleting it leaves at least three trees. For two copies of $K_4$,
test all $6!$ bijections and $2^5$ relative sign patterns up to common
negation. Exactly 24 cases exceed 13 in absolute determinant, all
with determinant magnitude 16 and cofactor gcd 4.

For the remaining steps Table~\ref{graphs} gives the finite tests.
For $h=7$, only $t=7$ matters. For $h=8$, $t\le6$ gives at most 20
and $t=7$ gives at most 24 by the seven-edge tree counts. For $h=9$,
$t\le8$ gives at most 45 by the eight-edge counts. For $t=9$ a graph
of rank three has at most $6^3/4=54$ trees by the matrix-tree theorem
and the arithmetic-geometric mean applied to its three nonzero
Laplacian eigenvalues, with sum at most 18. Lower ranks are immediate.
Thus at nine mixed edges only ranks four and five need testing.

\begin{table}[ht]
\centering
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$t$&threshold&point budget&bijections&tree test passed&signed lifts\\
\midrule
7&21&8&5,040&16&0\\
7&21&9&5,040&16&160\\
8&21&9&101,727,360&1,363,272&1,814,524\\
9&55&10&81,285,120&16,388&420\\
\bottomrule
\end{tabular}
\caption{Complementary trees and endpoint compatibility. The last column
counts signed endpoint assignments above threshold before testing pins.}
\label{graphs}
\end{table}

Here are the enumeration rules, including the cutoffs for loops.
For each admissible rank $r$, enumerate multisets of $t$ pairs of
distinct vertices on $r+1$ vertices in nondecreasing degree order
and identify vertex relabellings. Retain only graphs with more trees
than the threshold, counted by a Laplacian cofactor. At seven edges
there is one type each in ranks three and four, both with 24 trees.
At eight edges the loopless counts in ranks three, four and five
are $26,52,29$, with maxima $36,45,36$. Append a loop at each
possible vertex of the seven-edge survivors, allowing duplicate types.
Two loops leave at most 20 trees. A loop at seven or nine edges is
excluded by the bounds for one fewer edge. At nine edges the counts
in ranks four and five are 14 and 16.

Take graph pairs with complementary ranks, up to exchange, and permute
the second edge list. Discard if the unsigned complementary count
is too small. The determinant is a multilinear polynomial in the
relative signs, with coefficients given by products of complementary
incidence minors and Laplace signs. Evaluate it on all sign vectors
by successively replacing pairs $(a,b)$ of coefficients by
$(a+b,a-b)$. Retain one of each pair of opposite sign vectors.
Try both endpoint matchings on each edge, reversing the corresponding
relative sign when reversing a second edge. Record assignments within
the point budget. Negating all signs reflects one coordinate and
exchanging blocks swaps coordinates, both permitted board symmetries
also in the diagonal basis.

At $t=7$ there is no admissible lift on eight points. On nine
points with $t=8$, the only surviving determinant magnitudes above
34 are 36 and 37, in 32 and 8 signed lifts respectively. All 32
inverse denominators at 36 equal six. At $t=9$ there are 188, 104 and
128 lifts of determinant magnitudes $56,57,64$, with inverse denominators
$56,57,8$ respectively. The inverse denominators bound the affine indices
by divisibility. This proves the lemma.
\end{proof}

\section{Separating frequencies}
For $2\le m\le21$ put $w(m)=2b(m)-1$. When $h\le7$, Lemma~\ref{bound}
and \eqref{h} imply $m\le21$ and
\[
 s\ge b(m),\qquad \delta\ge s+b(m)-1\ge w(m)
\]
for a nonconstant connected frequency. Equality in the last bound
on $\delta$ forces $s=b(m)$. In using this implication one chooses
a witnessing face for the term in question. When $h\ge8$, necessarily
$\delta\ge17$, so this cannot upset these first defects.

A product of at least two nonconstant frequencies of orders at most
21 has order bounded by the product of the corresponding Fibonacci
bounds. Since $F_aF_b\le F_{a+b-1}$, the weight of a nonconstant
product (using $2b(m)-1$ also for larger $m$) is strictly less than
the sum of the weights. Through defect 17 this permits at most order
21 for such products, because the weight is odd. Through defect 18
it permits at most 34. Through defect 20 it permits at most 55.

Thus at defect $w(m)$, $2\le m\le21$, there is a single nonconstant
block of size $b=b(m)$ and all other blocks are singletons. Writing
$[j,\lambda]a_q$ for the coefficient of $n^j\lambda^n$, we get
\[
 [2q-w(m),\lambda]a_q
 =\frac{[1,\lambda]a_b}{(q-b)!}\qquad(q\ge b)
\]
at every primitive frequency of order $m$. At $q=8$ the left side
is nonzero by Parker's reduced denominator \cite[Theorem 1]{P8}.
This proves the first six columns of Theorem~\ref{transfer}.

At size nine, the bounds just proved and Lemma~\ref{bound} exclude
all orders above 21 except $22,\ldots,34,37$. Each has multiplicity
at most two since its first possible defect is 17. At size ten no order
above 55 except $56,57$ is possible, again with multiplicity at most
two. Indeed a block of order above 21 costs at least 17 and cannot
combine with another nonconstant block through defect 20. For $m>55$
we need $h\ge9$, costing at least 19. At defect 17 for the nine-point
orders and 19 for the ten-point orders, \eqref{h} forces respectively
$s=9,h=8$ and $s=10,h=9$. These assertions hold for the first
occurrence in arbitrary total size, since $h\le(\delta-1)/2$.
Once a double pole is proved at first occurrence, the same singleton
argument propagates its leading coefficient to every larger size.

\section{The faces with a possible double pole}
Let $s=9$ and $d\in\{22,\ldots,34,37\}$ or $s=10$ and
$d\in\{56,57\}$. For a connected selection, any singular cone face
of dimension at least two has $h=s-1$, $c=2s-1$ and $p=1$. This
follows from $c\le2s-1$ and Lemma~\ref{bound}. Its board face is
therefore an edge. Rotate so the tight bounds are vertical. Adding
all equalities within the top and bottom sets of points (the
\emph{ties}) and one bottom-to-top difference of one fixes all
differences modulo translations. The augmented homogeneous attacks
have rank $2s-3$. The width row is independent by consistency with
its nonzero right side.

Consequently there is a primitive integral shape $P$, normalized to
minimum zero on both axes, of vertical span $D$ and horizontal span
$w<D$. Primitivity means the gcd of coordinate differences is one.
On the cone face lattice the scale is integral by B\'ezout, and at
scale $a\ge0$ the height is $Da$ and the horizontal translation ranges
from zero to $(D-w)a$. Thus $D$ is the index and $d\mid D$.
The bounds force $D=d$. Its radial constant in Theorem~\ref{loc}
is $(d-w)/d^2$.

\subsection{Recovering the shapes}
Choose $2s-3$ independent augmented attack rows and the width row.
No tree contraction is required. Use Table~\ref{graphs} with $s$
points. With pure axes, deleting the width row from its forest
separates exactly one component into two levels a unit apart.
Try every nonconstant binary offset in one component on either axis.
A component pair can occur twice with different levels. At eight
mixed edges on nine points the enumeration finds either eight or
nine distinct pairs. With eight pairs try every nontrivial bipartition
of the occurrences of any one pair as well. At seven mixed edges
on nine points, and nine on ten, all points have distinct pairs.

Here is why the test loses no points. If a point is absent from
the mixed edges it must have a pure edge in each coordinate by full
rank. Eliminate it using one of each and substitute into the other
pure rows. This gives a full-rank system on one fewer point and
integral back substitution. In the only case needing this argument,
eight mixed edges on nine points, the pure rows are axis rows,
so the substituted system still has integral axis offsets and
homogeneous diagonals. Its inverse denominator bound of 21 follows
from the same forest reduction on eight points. Coincident points
can likewise be identified and an independent subsystem chosen.
The smaller bounds exclude both possibilities.

With pure diagonals only the seven-mixed-edge case on nine points
requires testing. In $(U,V)$ the pure rows are homogeneous.
Try each mixed row as the one with right side one, with the common
negative absorbed by inversion, then return to $(x,y)$. In all cases
solve the reduced linear equations exactly. Keep primitive shapes
of the requested long span with strictly smaller short span.
Normalize modulo translation and the eight square symmetries.
Every retained shape is checked to have attack rank $2s-3$, so it
really gives an edge by pinning its long extremes. These checks also
show that the maximum connected vertex denominator at ten is attained.
For example, the following points, divided by 57, give a vertex after
pinning the remaining translation at its minimum,
\[
 (0,0),(0,18),(16,20),(16,34),(18,18),(18,22),(28,22),(40,0),(40,34),(57,17).
\]
Disconnected vertices take lcms over their components. With largest
component size nine or eight the remaining components have index one.
With largest size seven, six or five the products are bounded by
$13\cdot2,8\cdot3,5\cdot5$, respectively, and smaller parts give at
most $3^2$. Thus 57 is the global maximum.

\section{The signed quotient-cone calculation}
For an oriented shape let $E$ be all its true attacks, $U,L$ the top
and bottom labels, and $B$ the ties. A subset $S\subset E$ (allowing
equality) contributes this edge precisely if
\begin{equation}\label{retain}
 \rank(S\cup B)=2s-3.
\end{equation}
In particular $S$ is connected because independent horizontal translations
of distinct components would survive the ties, in addition to vertical
translation and scaling. The points are distinct, so all $s!$
labellings cancel the factorial for unordered placements. Count each
orientation modulo translations once, including opposite scales as
separate oriented placements when distinct.

Subtract point $s$ from each of the others, so $P\in\Z^{2s-2}$.
Choose an integral functional $\ell(P)=1$. The deformation lattice is
$\Lambda=\ker S\cap\ker\ell\cap\Z^{2s-2}$ of rank $k=2s-3-\rank S$.
For $v\in\Lambda$ put
\[
 H(v)=\max_{i\in U}v_{iy}-\min_{j\in L}v_{jy},\qquad v_s=0.
\]
In the quotient by the face span the horizontal translation disappears.
To choose a representative, subtract the unique integral multiple of the
scale vector making $\ell$ zero, subtracting the corresponding multiple
of $d$ from height as well. The vertical translation $b$ and height
increment $N$ are then constrained just by
\[
 b+\min_L v_{jy}\ge0,\qquad N-b-\max_U v_{iy}\ge0.
\]
The two slacks independently range over nonnegative integers. Thus the
quotient value is $R_S(\zeta)/(1-\zeta)^2$, where $R_S$ represents
the lattice sum of $z^{H(v)}$ over $\Lambda$. This last notation
means rational continuation on the fan of linearity, keeping the full
quotient monomials until after summing. It requires no convergent
bilateral series. A different integral lift changes height by a multiple
of $d$ and leaves the character unchanged.

With $o(P)$ the number of orientations, define
\[
 W_d(\zeta)=\sum_P o(P)(d-w_P)
       \sum_{S\text{ satisfying }\eqref{retain}}(-1)^{|S|}R_S(\zeta).
\]
Since the series in board size is shifted by one from the height series,
Theorem~\ref{loc} gives
\begin{equation}\label{limit}
 \lim_{z\to\zeta}(1-z^d)^2 A_s(z)
       =\frac{\zeta}{(1-\zeta)^2}W_d(\zeta).
\end{equation}
Here $(1-e^{-d\epsilon})^2/\epsilon^2\to d^2$, cancelling the
normalization in the face integral. Disconnected selections have no
double pole at these orders by the defect bounds.

\subsection{Explicit sector sums}
The enumeration checks $k\le2$. In the open-face convention the origin
contributes one. Each open ray of primitive generator $u$ contributes
$z^{H(u)}/(1-z^{H(u)})$. A line has two such rays. In dimension two,
outward differences of tied coordinates relative to one reference
per side give two independent coordinates by \eqref{retain}.
Up to a linear function the height is $\max(0,x)+\max(0,y)$ for two
pairs, or $\max(0,x,y)$ for a triple. The former fan consists of
quadrants, the latter has rays $(-1,0),(0,-1),(1,1)$. Pull rays
back and make them primitive. Between adjacent generators $u,v$ the
open sector contributes
\[
 \frac{\displaystyle\sum_{a\in\Lambda\cap((0,1]u+(0,1]v)}z^{H(a)}}
 {(1-z^{H(u)})(1-z^{H(v)})}.
\]
The index $I$ of the two generators is the gcd of their two-row minors
in ambient coordinates, by saturation. Test coefficients in
$\{1/I,\ldots,1\}$ for integrality. There must be exactly $I$ points.
Checks exclude a zero denominator at the specified roots for every
used ray. The sector calculation therefore specializes the multivariate
identity without introducing a spurious singularity.

\subsection{Two ways to compute the signed sums}
At nine points we first use the linear relations on attack evaluations.
Let $G$ be a matrix with kernel equal to the image of $E$ over $\Q$.
Choose $2s-3$ independent rows of $E$ and append a width row to
obtain an invertible system. Express all remaining rows in the
chosen rows to construct $G$. With $J=E\setminus S$, the deformations
modulo scale are relations among columns $G_J$. Condition \eqref{retain}
means the columns indexed by $J\setminus B$ are independent. Otherwise
a nonzero evaluation supported there preserves the ties. Enumerate
these independent sets, allow arbitrary further deletions in $B$,
and assign $(-1)^{|E|-|J|}$. Lift a basis of relations by the inverse
at width zero, project by $v\mapsto v-\ell(v)P$, and use the saturated
sector calculation. This enumerates dependent attack selections with
their actual signs.

A second computation works directly in the integral quotient by $P$.
Complete $P$ to a unimodular basis by extended gcd operations. Process
the attack equations successively, branching on omission and inclusion.
For inclusion, restrict the current integral basis to the kernel by
unimodular column operations and reverse the sign. If an equation
already vanishes, the two branches cancel. Prune if the remaining
rows and independent tie differences cannot cut the current rank
to zero. At each surviving leaf check injectivity of the tie map.
Find the fan from actual extrema on each possible bend direction.
This time we use closed cones. On a line subtract the duplicated origin,
and in a plane subtract all closed rays and add the origin once.
For a closed sector use coefficients in $[0,1)$ in the numerator.
The two computations agree in every cyclotomic field at nine points.
They share the shape list. At ten points we use the second method and cross-check it with the first.

\section{Certificates and conclusions}
Table~\ref{witness} records the $33\,606$ nine-point classes and
one witness for each frequency. For prime $p$, $r$ has exact order $d$
in $\mathbb F_p^\times$ and the last column is the reduction of $W_d$
at $r$. All denominators are units, so one nonzero value proves
nonvanishing in $\Q[z]/(\Ph_d)$ and hence at every primitive root.
The repository also gives the exact rational remainders.

\begin{table}[ht]
\centering
\begin{tabular}{rrrrr}
\toprule
$d$ & Classes & $p$ & $r$ & $W_d(r)\bmod p$\\
\midrule
22&15675&100057&62912&79562\\
23&7408&100189&94585&29964\\
24&3690&100057&82572&46596\\
25&3144&100151&93955&59450\\
26&2153&100049&33914&38410\\
27&851&100279&66362&40348\\
28&200&100129&56829&62436\\
29&299&100109&40520&28035\\
30&42&100291&29106&8964\\
31&103&100069&96602&59827\\
32&17&100129&20584&12036\\
33&13&100057&99242&70392\\
34&3&100267&88355&99843\\
37&8&100049&89143&99113\\
\bottomrule
\end{tabular}
\caption{Nonvanishing witnesses for nine queens.}\label{witness}
\end{table}

At 37 the result has a short check. The eight classes have short
spans $17,18,19,20,22,22,29,32$. The last is Parker's example
\cite{PV}. Each has eight orientations, unique long extremes, and
exactly 15 independent attacks. Thus $W_{37}=-8\sum_w(37-w)=-936$.
For ten queens there are 11 classes at 56 and 26 at 57. With
$f_j=(1-\zeta^j)^{-1}$ the direct computation gives
\begin{align*}
 W_{56}&=-3824+152(f_{17}+f_{40})+24(f_{24}+f_{33}),\\
 W_{57}&=-8864+208(f_6+f_{52})+160(f_{10}+f_{48})\\
       &\hspace{20mm}{}+40(f_{18}+f_{40})+184(f_{24}+f_{34}).
\end{align*}
Since $\Re f_j=1/2$, the real parts are $-3648$ and $-8272$.
Equation~\eqref{limit} and propagation now prove Theorem~\ref{transfer}.

The exponents at nine, in the first seven columns of
Theorem~\ref{transfer}, are $14,12,10,8,6,4,2$. Together with
$e_9(1)=19$ and the exclusions above this proves the factorization
in Theorem~\ref{main}. Uniqueness of exponential-polynomial expansions
gives the least period as the lcm of the surviving orders. A recurrence
annihilator must clear the reduced denominator, and conversely its
coefficients supply an eventual recurrence. Since
$\sum_{m=1}^{34}\varphi(m)=360$, the degree is $477+2(360+36)=1269$.

\begin{corollary}
For every $q\ge10$ the recurrence order is at least
$2181+912(q-10)$. For every $q\ge9$ the joint minimum period of the
coefficients of $n^{2q-j}$ for $0\le j\le18$ is the nine-queen period.
\end{corollary}
\begin{proof}
The known orders have total totient $360+36+24+36=456$, and all
exponents increase by two per added queen. At ten the contribution
is $1269+2(396+24+36)=2181$. Through defect 18 the connected bound
$h\le8$ and the product inequality exclude every order outside
$1,\ldots,34,37$. Each of these orders appears by defect 17.
\end{proof}

\paragraph{Reproducibility.}
From the root of \cite{code}, run \texttt{python verify.py},
\texttt{python classify.py}, \texttt{bash nine/check.sh},
\texttt{bash audit/check.sh} and \texttt{bash ten/check.sh}.
These use Python, SymPy and GNU C++17 with local computation.
The supplementary audit describes the intermediate checks and the
shared dependencies. No nine-queen numerator is assumed.

\paragraph{Disclosure.}
This manuscript and the accompanying computations were developed with
OpenAI ChatGPT and Codex. The text is primarily AI-generated.
The manuscript is distributed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

\end{document}